\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Connecting metrics with a Laplace eigenvalue of prescribed multiplicity},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title{Connecting metrics with a Laplace eigenvalue of prescribed multiplicity}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{Primary 58J50; Secondary 35P15, 53C21}
\keywords{Laplace spectrum, eigenvalue multiplicity, space of metrics, spectral prescription}

\newcommand{\Met}{\operatorname{Met}}
\newcommand{\pr}{\operatorname{pr}}
\begin{document}
\begin{abstract}
On a closed connected smooth manifold of dimension at least two, the metrics possessing a positive Laplace eigenvalue of multiplicity exactly \(m\) form a nonempty path-connected set for every \(m\ge1\). A finite-complex family carrying a continuously marked such eigenvalue is null-homotopic after the marking is forgotten. We also prescribe simultaneous multiplicities in finitely many disjoint high-frequency windows without prescribing absolute spectral indices.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Spectral prescription asks how eigenvalues of a geometric operator can be placed by varying its underlying metric. Colin de Verdière \cite{CdV} established finite initial-spectrum prescription on closed manifolds of dimension at least three, and the associated strong transversality principle relates local splitting of a multiple eigenvalue to perturbations of a symmetric matrix. Greilhuber and Kepplinger \cite{GK} analyze the strata of metrics with a repeated Laplace eigenvalue, including their codimension and exceptional nontransverse clusters. The local realization results of Nifa \cite{Nifa} include second-order indefinite directions at nontransverse clusters and local matrix prescription even when the first derivative is singular.

A different issue concerns the global topology of the union over all spectral indices. A multiple eigenvalue may move, and a different eigenvalue with the desired multiplicity can serve as a witness later along a path. Question 4.11 of \cite{GK} asks whether the union is connected. We establish path-connectedness and a filling result for families carrying a marked eigenvalue, by placing regular multiple eigenvalues in high-frequency windows.
For a closed connected smooth \(n\)-manifold \(M\), \(n\ge2\), equip \(\Met(M)\) with its smooth topology and use the nonnegative scalar Laplace operator. For a positive integer \(m\) set
\[
 X_m=\{g\in\Met(M):\exists\lambda>0,\ \dim\ker(\Delta_g-\lambda)=m\}.
\]
A marked family is one on which such a \(\lambda\) has been chosen continuously. A positive eigenvalue is regular if metric variations span all symmetric matrices on its eigenspace under the first variation of the cluster matrix.
\begin{theorem}\label{thm}
The set \(X_m\) is nonempty and path-connected. Every marked family on a finite simplicial complex \(K\) extends, after a homotopy in \(X_m\), to the cone \(CK\). Thus the inclusion of a fixed first-index exact multiplicity stratum into \(X_m\) induces zero on all homotopy groups. On the filling stage, for every positive integer \(r\), writing \(d=\dim CK\), one can arrange that at every point at least \(r\) out of \(d+r\) fixed distinct numbers above any prescribed cutoff are regular eigenvalues of exact multiplicity \(m\).
\end{theorem}
The connectivity result concerns the whole union \(X_m\). The finite-complex homotopy statement begins with a continuously marked family, including families in a fixed first-index stratum; the index of a witness in the filling can change. Restricting to positive eigenvalues is natural, since the zero eigenvalue is simple on a connected closed manifold.

Section~\ref{sec:local} regularizes compact marked families, reserves flat insertion balls, and constructs a reflection-invariant spherical model with an isolated regular wholly odd eigenspace. Section~\ref{sec:attach} attaches scaled models by thin necks, controls mass concentration and spectral convergence. Section~\ref{sec:slope} constructs localized approximate eigenfunctions and estimates the slopes of a constrained complementary spectrum. Section~\ref{sec:avoid} avoids simultaneous collisions in the spectral controls and uses a weighted Schur-complement contraction to obtain exact multiplicities across the cone.

\section{Finite-dimensional reductions}\label{sec:local}
On an isolated cluster identify the changing \(L^2\) spaces by the square root of the density ratio, project a fixed basis into the varying cluster, and normalize by its Gram inverse square root. Writing \(a,b\) for Dirichlet energy and mass forms, the compressed matrix \(F\) is symmetric. At a scalar value \(\lambda I\) its derivative is \((D(a-\lambda b)[h](u_i,u_j))_{ij}\); differentiating orthonormality cancels the frame terms. The following two consequences of the local reduction are needed.

\begin{lemma}\label{reg}
A compact finite-complex marked family can be moved through marked families to a piecewise smooth regular family, Euclidean on any preassigned finite number of sufficiently small coordinate balls. The correction controls may be supported off these balls. On \(S^n\) there is a metric invariant under a coordinate reflection, Euclidean at a fixed point of that reflection, with an isolated regular exact \(m\)-fold eigenvalue whose space is wholly odd. The regular controls can be reflection invariant and supported away from that point.
\end{lemma}
\begin{proof}
\emph{Step 1: The conformal Hessian and its two signs.}
We develop the local realization mechanism of \cite{Nifa} in the form needed for the reflection-invariant controls. For a conformal metric \(e^{2f}g\), put \(\phi=e^{(n-2)f/2}\) and express a trial function as \(v/\phi\). Integrating the mixed gradient term by parts leaves the fixed-frequency operator
\[
 \Delta_g-\lambda+V_f,\qquad V_f=-\phi^{-1}\Delta_g\phi-\lambda(e^{2f}-1)
\]
with mass density \(e^{2f}\). Its potential derivative at zero is \(L=-(n-2)\Delta_g/2-2\lambda\). Indeed,
\[
 \langle Lf,f\rangle=-\tfrac{n-2}{2}\|df\|_2^2-2\lambda\|f\|_2^2
 \le-2\lambda\|f\|_2^2.
\]
For \(n>2\), the spectral theorem and elliptic regularity make \(L\) invertible on smooth functions; for \(n=2\) it is the nonzero scalar multiplier \(-2\lambda\).

Let \(P\) project onto the \(\lambda\)-eigenspace and let \(R_\lambda\) be the complementary resolvent. A nonzero symmetric cokernel matrix \(\mathsf C\) determines
\(k(x,y)=\sum\mathsf C_{ij}u_i(x)u_j(y)\), with \(k(x,x)=0\) because \(\mathsf C\) annihilates every \(PvP\). The kernel is not identically zero: the evaluation vectors \((u_1(x),\ldots,u_m(x))\) span the eigenspace coordinate space by linear independence, so an identically zero kernel would force \(\mathsf C=0\). For \(PvP=0\), differentiate the eigenvector equation in the complementary space and pair the second derivative with \(\mathsf C\). Dividing by two gives
\[
 -\sum_{ij}\mathsf C_{ij}\langle vu_i,R_\lambda(vu_j)\rangle .
\]
Indeed the first complementary component is \(-R_\lambda(vu_i)\); the second potential variation pairs to zero by diagonal vanishing. The mass variation multiplies a matrix beginning in degree two and does not contribute.

As in the potential calculation of \cite[Section 3]{Nifa}, high-frequency localization tests both signs on arbitrarily large subspaces. For some \(x\), the function \(k(x,\cdot)\) is a nonzero eigenfunction. Strong unique continuation gives a finite order of vanishing at \(x\). Let \(l\) be the smallest such order over all \(x\), and \(P_x(h)\) the degree-\(l\) Taylor term in \(k(x,x+h)\). All lower terms vanish identically on the diagonal, and a nonzero coefficient of \(P_x\) stays nonzero on an open patch. The relation \(k(x,x+h)=k(x+h,x)\) gives \(P_x(h)=P_x(-h)\), so \(l\) is even and at least two. The eigenvalue equation in the second variable gives \(\Delta_{g(x)}P_x=0\) on taking its lowest homogeneous term. Wherever \(P_x\ne0\), its spherical mean with respect to \(g(x)\) vanishes, and it takes both signs.

Choose a smooth real bump \(\zeta\) on a coordinate patch and set \(v=\zeta\cos(t x\cdot\xi)\). For the phase \(\varphi=x\cdot\xi\), the conjugated differential operator is
\[
 e^{-it\varphi}(\Delta_g-\lambda)e^{it\varphi}
 =t^2p-2it\langle d\varphi,d\,\cdot\rangle_g+it\Delta_g\varphi+\Delta_g-\lambda,
 \qquad p(x,\xi)=|\xi|_g^2 .
\]
Recursively solve the inverse equation in powers of \(t^{-1}\). The highest amplitude-derivative part at order \(t^{-2-j}\) is the degree-\(j\) Taylor coefficient of the reciprocal principal symbol \(p(x,\xi+\eta)^{-1}\), evaluated with \(\eta=-i\partial_x\) acting on the amplitude alone. This follows by recursion from the first-order phase term and the principal second-order part of \(\Delta_g\); derivatives falling on symbol coefficients or the zero-order phase-divergence term have smaller amplitude-derivative order.

Upon pairing with \(\mathsf C\), every term of transverse order less than \(l\) vanishes. In the degree-\(l\) Taylor coefficient every metric trace vanishes by harmonicity, and differentiating the reciprocal principal symbol gives the remaining coefficient \((-1)^l2^ll!p^{-l-1}\). The two opposite phase products contribute their factor \(1/2\); the same-sign products are negligible by integration by parts. The resulting leading contraction is
\[
 \frac{(-1)^{l/2}2^{l-1}l!}{t^{l+2}}
 \int \zeta^2 P_x(\xi^\sharp)|\xi|_g^{-2l-2}\,dv_g+O(t^{-l-3}).
\]
The inverse recursion can be continued to any finite order with compactly supported amplitudes. Projection onto the eigenspace is rapidly decreasing by nonstationary phase, and the bounded complementary inverse controls the remaining error after a sufficiently long expansion. Take as many disjoint subpatches as needed where the leading term has one sign, and correspondingly for the opposite sign. Cross terms decay to every order because the complementary resolvent kernel is smooth between separated supports. This gives arbitrarily large positive and negative subspaces; imposing the finitely many linear constraints \(PvP=0\) still leaves both indices unbounded.

\emph{Step 2: Saddle lifting and independent directions.}
Write the cluster map in local coordinates as \((y_1,G(y_1,z))\), separating the first-order range by the implicit function theorem. If the complementary dimension is \(c>0\), the quadratic map \(Q=\tfrac12D_z^2G\) admits arbitrarily many mutually \(Q\)-orthogonal vectors with \(Q(u_{ij}^{\pm})=\pm e_j\). Indeed in any finite-codimension restriction the same index condition holds. On the dual unit sphere compactness selects a finite sum of negative test spaces \(H\), with an inner product and some \(\epsilon>0\), such that each unit functional is at most \(-\epsilon\) on the quadratic image of the unit sphere of some \((c+2)\)-dimensional subspace of \(H\). Minimize \(|Q(w)-y|^2\) on the closed unit ball of \(H\) for \(|y|<\epsilon/3\). If the residual at a minimizer is nonzero, denote its unit direction by \(e\). In the corresponding negative space choose a unit \(h\perp w\) with \(DQ(w)h=0\). 

At an interior minimizer \(w+th\) strictly decreases the objective to second order. On the boundary comparison with zero gives \(|Q(w)|\le2|y|\), and the curve \(w\cos t+h\sin t\) strictly decreases it since \(\langle e,Q(h)-Q(w)\rangle<0\). This proves surjectivity onto a small ball and hence everywhere by homogeneity. Iterating in the common polarization-orthogonal complement of earlier vectors imposes only finitely many linear conditions, giving all the stated blocks.

For a list of blocks set \(J_v(w)=\tfrac12\sum_{ij}v_i((1+w_j)u_{ij}^++(1-w_j)u_{ij}^-)\), where \(|v|=1\). Then \(Q(J_v(w))=w\). For a continuous small lift \((y_1,z)\), update \(z\) by \(hJ_v(w)\), with continuous \(h\ge0\) zero precisely on the closed data to be kept. Choose continuous \(v\) on \(h>0\) making all coefficients of \(h^{-1}D_zG(y_1,z)J_v(w)\) uniformly small. For this, split the block coordinates into \(\dim P+1\) groups of size larger than the number of coefficients, with \(P\) the parameter space. Cover by sets on which the scaled linear constraints have small oscillation; take a subordinate locally finite partition of multiplicity at most \(\dim P+1\). Its barycentric subdivision has stars of equal face dimension disjoint; on the star of a face use a unit kernel vector chosen at its center in the coordinate group of that dimension. Add these vectors with the subdivision weights, normalizing in Euclidean norm. At each point distinct nonzero summands use orthogonal groups, giving the asserted uniform error after normalization. Taylor's formula then makes the increment divided by \(h^2\) \(C^1\)-close to \(w\), within \(1/3\) on a fixed ball on shrinking the original neighborhood. A contraction selects \(w\) giving zero increment; its derivative in \(w\) is onto. Corrections tend to zero at \(h=0\) in every smooth seminorm since only finitely many smooth vectors are used. Starting at the center, the same argument realizes any sufficiently small matrix at a regular point by taking the target smaller than the fixed \(h^2\)-scale.

\emph{Step 3: Regularization and reserved flat balls.}
Apply this construction in finitely many parameter charts with the initial time and chart edges fixed; at later times regularity can be preserved in previous charts by arbitrarily small corrections or by keeping their regular closed cores fixed. This regularizes each marked scalar matrix without a global eigenbasis. On a compact regular family take finitely many fixed tensors giving surjective \(A_q\) throughout; \(A_q^*(A_qA_q^*)^{-1}\) gives bounded right inverses and the tensors may be cut off in small balls by the integral formula for the derivative. Interpolate the metrics piecewise smoothly over a fine subdivision, correcting the traceless cluster matrix continuously by those controls. This preserves multiplicity; the finite-dimensional implicit solution at the endpoint is piecewise smooth. At a reserved point, the cutoff flow of \(-(\log g_q(0))x/2\) normalizes the metric value to the identity. Cut off the remaining deviation on a small ball and correct the original scalar matrix off the ball; the forms and their cluster derivatives change little in the uniform metric norm. This makes all reserved balls Euclidean.

\emph{Step 4: The wholly odd reflection model.}
The invariant cluster realization in \cite[Section 9]{Nifa} is relevant to this step; the additional requirement here is the isolated wholly odd block at a flat reflection-fixed insertion ball. For the model begin with the degree \(l'\) round spherical harmonics. Write \(D_y=\sum_{k=2}^{n+1}\partial_{x_k}^2\) for the signed Euclidean second-derivative sum in the transverse variables. Odd harmonics include restrictions of the homogeneous polynomials \(\sum_{j\ge0}(-1)^jx_1^{2j+1}D_y^jP/(2j+1)!\) for homogeneous \(P(x_2,\ldots,x_{n+1})\) of degree \(l'-1\). The sum terminates and successive terms cancel under \(\partial_{x_1}^2+D_y\); its normal derivative on \(x_1=0\) is \(P\). Thus the construction is injective in \(P\), and the odd dimension is unbounded for \(n\ge2\). On reflection-invariant metrics use simultaneous even and odd symmetric blocks. A block-diagonal cokernel functional commutes with reflection and annihilates all first variations by averaging. In the preceding oscillatory argument take a small patch disjoint from its mirror; adding each test to its reflection doubles the leading term and gives rapidly decreasing cross terms. The finite moment constraints and \(L^{-1}\) preserve symmetry. The same saddle construction therefore realizes a nearby block-diagonal matrix at a regular point, taking precisely \(m\) equal values in the odd block and keeping all other values separated from these. On compression to this block the frame commutator vanishes at a scalar matrix, hence surjectivity persists. Flatten a small ball about a fixed point equivariantly, keeping the isolated scalar matrix by invariant controls off the ball. This proves the lemma.
\end{proof}

\section{Attaching the models}\label{sec:attach}
We keep a fixed finite number of attachments. Choose
\[
 \varepsilon=\rho^{1+1/(2n)},\qquad T=\log^2(1/\rho),\qquad \delta=\varepsilon/\rho.
\]
Remove Euclidean balls of physical radius \(2\varepsilon\) in the exterior metric and a sphere carrying a model \(s^2h(v)\) with a finite vector of controls \(v\). Join the boundary sections by two copies of a fixed smooth transition scaled by \(\varepsilon\), and a round cylinder of radius \(\varepsilon\) and length \(\varepsilon T\). The transition is a warped product Euclidean near one end and cylindrical near the other. All coordinates and controls on the model are fixed off a neighborhood of the pole. To interpolate, first replace the original small ball by the model with \(s=\varepsilon/r_0\) and tube length \(\varepsilon\), for fixed small \(r_0>0\), using convex interpolation of the two smooth ball metrics with common outer collar after rescaling. Then increase \(s\) to \(\rho\) and stretch the cylinder to length \(\varepsilon T\). This is a homotopy on the original smooth manifold: spherical cap replacement uses a standard ball with collars, and smooth radial identifications and stretching away from the endpoints identify all domains. Each chosen \(\rho\) is strictly positive.

\begin{lemma}[Mass concentration]\label{lem:mass}
Write \(B=\int u^2\) and \(E=\int|du|^2\). For the new portion \(U\) at any stage,
\begin{equation}\label{mass}
 B_U\le C\big[(s^n+(1+T)\varepsilon^n)(1+\varepsilon^{2-n}(1+|\log \varepsilon|+T))+s^2+\varepsilon^2\big](B+E)=o(1)(B+E).
\end{equation}
On the endpoint inner Neumann region (model plus one transition and cylinder, cut at the outer cylinder end), rescaled to unit model size, the added transition and tube satisfy
\[
 C[(1+T)\delta^n(1+\delta^{2-n}(1+|\log\delta|+T))+\delta^2](B+E)=o(1)(B+E)
\]
as an upper bound on their mass.
\end{lemma}
\begin{proof} On a punctured manifold a function on an annulus of radii \(2\varepsilon,4\varepsilon\) extends across the hole with energy at most \(C E_{\mathrm{ann}}\) and mass at most \(C(B_{\mathrm{ann}}+\varepsilon^2E_{\mathrm{ann}})\), by subtracting its mean and scaling the fixed-annulus extension; the annulus is connected for \(n\ge2\). From a fixed exterior annulus to the port, radial Cauchy--Schwarz bounds the squared mean at the port by \(C[B+\varepsilon^{2-n}(1+|\log \varepsilon|)E]\), integrating \(r^{1-n}\). On the model first subtract its bulk mean, using the scaled Poincar\'e bound \(Cs^2E\) for its mass deviation; the squared port-to-bulk difference satisfies the same radial estimate without \(B\). 

A scaled transition changes the squared difference of endpoint means by at most \(C\varepsilon^{2-n}E\); the cylinder costs \(CT\varepsilon^{2-n}E\). Nonconstant sections have mass at most \(C\varepsilon^2E\) by the transverse spectral gap. Multiplication by the respective volumes gives \eqref{mass}; \(\rho^n\varepsilon^{2-n}\) tends to zero by a positive power even before logarithmic factors. The first interpolation stage obeys the same estimate by fixed-ball scaling. For the rescaled Neumann region, repeat the radial and transverse estimates in unit model scale, with port radius \(\delta\), using the model bulk as the fixed reference region. This gives the displayed inner bound. As \(\delta=\rho^{1/(2n)}\), its logarithmic factors are dominated by positive powers of \(\delta\).
\end{proof}

\begin{proposition}[Uniform spectral convergence and count]\label{prop:convergence}
Bounded spectra counted with multiplicity converge to the original exterior spectrum along the entire insertion homotopy and to the closed sphere model spectrum in the rescaled Neumann region, respectively, uniformly for compact background and control parameters. In the inner region the compressed cluster matrices converge in \(C^1\) of controls. At the endpoint the number of full-spectrum eigenvalues below the upper endpoint of a fixed bounded scaled window is at most \(C\rho^{-n}\); this holds also for fixed finite-codimension form restrictions.
\end{proposition}
\begin{proof}
For upper bounds flatten finitely many fixed smooth trial functions to their central values on an annulus of radii \(2\varepsilon,4\varepsilon\) (or \(2\delta,4\delta\)); the extra energy is \(O(\varepsilon^n)\) (respectively \(O(\delta^n)\)). Extend constantly. Conversely fill the hole by the bounded extension and take weak \(H^1\), strong \(L^2\) subsequences of bounded eigenfunctions. Equation \eqref{mass} and its inner analogue preserve all limiting mass pairings. Lower semicontinuity off the point, exhaustion and min--max give the lower bound, and testing against the modified trial functions gives the limiting equation. Equality of limiting energies gives strong convergence on compacta away from the point. Compactness of the background parameter set makes these conclusions uniform. 

A Riesz contour around a fixed cluster controls the operator norm of the form inverse by \(\sup_\lambda(1+\lambda)/|\lambda-z|\). Bounded relative parameter derivatives of the forms give uniform second and higher derivatives by the inverse differentiation formula. Hence the compressed cluster matrices in compactly supported test frames converge also in \(C^1\) of controls by finite differences. Piecewise Lipschitz background changes have uniform piecewise Lipschitz estimates by form comparison.

At the endpoint use \(a=\rho^2E\), mass \(B\), energy norm \(\|u\|_{\mathcal H}^2=a+B\). In a fixed bounded scaled window the numbering of the full spectrum is at most \(C\rho^{-n}\). Neumann bracketing at the joins reduces this to the exterior (fill the hole with the bounded extension, compare with a compact-background Weyl upper bound), model (fixed rescaled cutoff), transitions (fixed domains at cutoff \(O(\delta^2)\)) and cylinders (only the constant transverse and longitudinal modes survive, since \(\delta T\to0\)). Restricting the form domain to a finite-codimension subspace does not increase the count by the min--max principle.
\end{proof}

\section{Local columns and fixed constraints}\label{sec:slope}
For the isolated all-odd model cluster choose \(D_m=m(m+1)/2\) independent controls \(v\) in the span of the tensors of Lemma~\ref{reg}. Let \(F_\delta(v)\) be the matrix in the inner Neumann region with a polar-normalized frame obtained by projecting fixed odd tests supported off the pole. On a small window \(J\) about the central eigenvalue there are uniformly smooth \(V_\delta(x)\) such that \(F_\delta(V_\delta(x))=xI\). In fact \(F_\delta\to F_0\) in \(C^1\), \(DF_0\) invertible, and the contour bounds control higher derivatives. The uniform inverse theorem provides bounded first and second derivatives and \(V_\delta\to V_0\). The whole \(m\)-cluster remains odd since the deformations and projections preserve the reflection.

In the final cylinder, at unit inner scale, the angular constant mode of every such vector vanishes. The coefficient in a mode of angular eigenvalue \(\sigma\ge n-1\) is \(c_\sigma\cosh(\sqrt{\sigma/\delta^2-x}(\delta T-u))\), \(0\le u\le\delta T\), by the far-end Neumann condition. On the last half-cylinder mass and energy are \(O(e^{-cT})\) times the whole-cylinder bounds, by translating the hyperbolic sines and cosines to the first half and summing. Cut off to zero in the last quarter; first and second cutoff derivatives cost only powers of \((\delta T)^{-1}\). Thus the cutoff error is \(O(\rho^\infty)\), meaning \(O_L(\rho^L)\) for every fixed \(L\). Restoring physical size, multiply by \(\rho^{-n/2}\) to retain unit mass and extend by zero. For each site \(i\) this gives \(m\) columns \(\Psi_i\) with
\[
 \Psi_i^*B\Psi_i=I+O(\rho^\infty),\quad
 \|\Psi_i\|_{\mathcal H}\le C,\quad
 \|(a-x_i B)\Psi_i\|_{\mathcal H^*}=O(\rho^\infty).
\]

On the base \(K\), first regularize and flatten as in Lemma~\ref{reg}. Extend the exterior background over \(P=CK\) by convex interpolation to a common central metric, keeping the flat balls. With \(N=d+r\) sites select pairwise disjoint compact subintervals \(I_i\) of positive length in \(J\). Allow \(x_i\in I_i\) and independent control corrections \(\eta_i\), setting \(v_i=V_\delta(x_i)+\eta_i\). On the base retain the old low scalar cluster matrix during the insertion homotopy by the fixed exterior control tensors of Lemma~\ref{reg}. Indeed the uncorrected low matrix error is uniformly \(o(1)\), and its control derivative composed with the bounded base right inverse tends to the identity on a small ball. Contraction in this right-inverse slice gives unique small corrections, continuous even in the absence of a global frame (the constructions commute with orthogonal conjugation). Their first \(x,\eta\) derivatives at the endpoint are \(o(1)\): the low matrix converges uniformly and independently of model controls with uniform second derivatives. 

Extend the corrective coefficients radially from the base, cutting them off before the cone point. They are piecewise Lipschitz in the base, smooth with bounded derivatives in the spectral controls, and supported off all attachment sites. Thus only an \(o(1)\) exterior sensitivity remains in varying the target frequencies.

For site \(i\) take the fixed map \(L_i\) pairing \(\rho^{n/2}u\), in unit model coordinates, against its \(m\) original cutoff tests using the fixed reference density. The form domain \(W_i=\ker L_i\) is independent of all parameters, and \(L_i\Psi_i\) is uniformly invertible. Thus \(\mathcal H=W_i\oplus\operatorname{im}\Psi_i\) with bounded projections. At \(\eta=0\), write \(\theta_{ij}(p,x)\) for the ordered eigenvalues of the restricted form pair \((a,B)\) on the fixed codimension-\(m\) subspace \(W_i=\ker L_i\). In a bounded interval the branches have uniform piecewise Lipschitz bounds by comparing forms and applying min--max. At most \(C\rho^{-n}\) indices can enter.

\begin{lemma}\label{slope}
In a fixed sufficiently small band \(|\theta_{ij}-x_i|<\sigma_0\), for all sufficiently small \(\rho\), along any control line segment remaining in the band the Lipschitz constant of \(\theta_{ij}\) is at most \(1/4\) in the maximum norm.
\end{lemma}
\begin{proof}
For a sequence with \(\rho\to0,\ |\theta-x_i|\to0\), let \(u\) be any normalized constrained eigenfunction. Then \((a-\theta B)(u,\cdot)=\beta\cdot L_i\). Testing on \(\Psi_i\) bounds \(|\beta|\le C(|\theta-x_i|+O(\rho^\infty))\). On each unit model the rescaled functions admit filled-hole extensions bounded in \(H^1\). A subsequential limit solves the eigenvalue equation at the limiting frequency off the pole, hence on the whole sphere as points have zero \(H^1\)-capacity in \(n\ge2\) (logarithmic cutoff in dimension two). The \(k\ne i\) model has no eigenvalue there: in its common window the only eigenvalue is the different limiting \(x_k\). On site \(i\) the fixed \(m\) pairings vanish, so the limit is zero there as well. Testing the inhomogeneous equation with a compact cutoff squared times \(u\) gives strong energy convergence to zero on the control supports using strong \(L^2\) convergence and \(\beta\to0\). 

As exterior derivatives are \(o(1)\) and the necks fixed, the derivative of \(a-\theta B\) on this entire normalized constrained eigenspace is \(o(1)\) for control directions of norm at most one. Along each control line with background \(p\) fixed, the restricted forms \(a,B\) depend smoothly on the controls. At a crossing the finite-dimensional Riesz projection onto the isolated cluster, with a smoothly mass-orthonormalized frame, reduces the problem to a smooth family of symmetric matrices. The min--max principle gives the one-sided slopes as eigenvalues of the derivative form on the repeated eigenspace. The sequential assertion provides a common band and threshold by contradiction, and integration of the a.e. slope along the segment gives the conclusion.
\end{proof}

The slope bound isolates simultaneous collisions: near a target the constrained eigenvalues vary slowly with the controls, allowing a finite-dimensional volume estimate on the bad parameter set.

\section{Avoiding simultaneous collisions}\label{sec:avoid}
Put \(d_i(p,x)=\min_j|\theta_{ij}(p,x)-x_i|\) and \(\tau=\rho^{n(d+1)+1}\).
\begin{lemma}[Avoidance of simultaneous collisions]\label{lem:avoid}
For sufficiently small \(\rho\) the \(x_i\) can be fixed in their assigned intervals so that for every \(p\in P\) at most \(d\) of the \(d_i(p,x)\) are at most \(2\tau\).
\end{lemma}
\begin{proof}
Cover each face by a \(\tau\)-net; there are at most \(C\tau^{-d}\) net points. A collision at \(p\) gives distance at most \(C_1\tau\) at the nearest net point. Fix one net point, \(d+1\) different sites, and one index at each site. Ordinary form comparison and min--max give a common Lipschitz bound \(L_0\) for branches in the bounded windows in the control coordinates. Subdivide the parameter box into finitely many fixed convex subboxes of maximum-norm diameter less than \(\sigma_0/[2(L_0+1)]\). For sufficiently small \(\rho\), \(C_1\tau<\sigma_0/2\). If a branch is within \(C_1\tau\) of its target at \(x\), then for any \(y\) in the same box,
\[
 |\theta_{ij}(p,y)-y_i|\le C_1\tau+(L_0+1)|y-x|_\infty<\sigma_0 .
\]
Thus the comparison segments all stay in the required bands. With the other coordinates fixed, two simultaneously bad points \(x,x'\) satisfy, on the coordinate with largest displacement, by Lemma~\ref{slope},
\[
 |x-x'|_\infty\le 2C_1\tau+\tfrac14 |x-x'|_\infty.
\]
Hence the slice has \((d+1)\)-volume \(O(\tau^{d+1})\). By Fubini and summing over the indices, the bad volume is \(O(\tau^{-d}\rho^{-n(d+1)}\tau^{d+1})=O(\rho)\). The original box has fixed positive volume. Fix any remaining \(x\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm}]
Use the fixed targets selected in Lemma~\ref{lem:avoid}.

On \(d_i\ge\tau\) put \(A_i(\eta)=a_\eta-x_iB_\eta,\ T_i=A_i|_{W_i}\). The self-adjoint restricted form at zero has a spectral gap of size at least \(\tau\) about the target; its inverse in the energy-space/dual pairing is bounded by
\[
 \sup_j\frac{1+\theta_{ij}}{|\theta_{ij}-x_i|}\le C/\tau .
\]
Uniform form estimates give \(\|T_i(\eta)-T_i(0)\|\le C_1|\eta|_\infty\). On the ball \(|\eta|_\infty\le\tau^3\),
\[
 \|T_i(0)^{-1}(T_i(\eta)-T_i(0))\|\le CC_1\tau^2\le\tfrac12
\]
for sufficiently small \(\rho\). The Neumann series gives \(\|T_i(\eta)^{-1}\|\le2C/\tau\) throughout the ball. Define \(K_i=A_i(\cdot,\Psi_i)|_{W_i}\), \(U_i=\Psi_i-T_i^{-1}K_i\) and \(S_i=U_i^*A_iU_i\). Since \(A_i(W_i,U_i)=0\) and \(L_iU_i=L_i\Psi_i\) is invertible, the full kernel of \(A_i\) is \(U_i\ker S_i\); its dimension equals \(m\) exactly when \(S_i=0\). In particular
\[
 S_i(0)=O(\rho^\infty),\quad
 \|U_i-\Psi_i\|\le C\tau^{-1}(O(\rho^\infty)+|\eta|_\infty),\qquad
 \partial S_i=U_i^*(\partial A_i)U_i .
\]
The derivative of \(U_i\) lies in \(W_i\), proving the last formula. Restricted to \(\Psi_i\) the home-site control derivative at zero is \(J_i=DF_\delta(V_\delta(x_i))\): the cutoff is one on the support of the control and the exact inner eigenvalue is scalar. The other controls miss its support. Uniform second derivative and inverse bounds then give \(J_i^{-1}DS_i=\pr_i+o(1)\) throughout the control ball, including the exterior low-frequency correction.

Take the continuous weight \(\chi_i=\max(0,\min(1,d_i/\tau-1))\). The simultaneous map with component \(\chi_i(\eta_i-J_i^{-1}S_i(\eta))\) for \(d_i>\tau\), zero otherwise, is continuous across the cutoff, uniformly contractive with constant less than \(1/2\), and sends zero to \(O(\rho^\infty)\). The unique fixed point in the ball depends continuously on \(p\). For every \(\chi_i=1\) we have \(S_i=0\). There are at least \(r\) such sites at every point; the derivative estimates also show simultaneous surjectivity of the corresponding cluster compressions. They produce exact regular eigenvalues \(x_i/\rho^2\), above the prescribed cutoff for sufficiently small \(\rho\).

On the base insert the models with the final parameters just determined, retaining the original low marking throughout the attachment homotopy. Its endpoint lies on the cone family just built and carries both old and new witnesses. Concatenating the attachment homotopy with the continuous cone family of smooth metrics gives a null-homotopy entirely within \(X_m\). For two arbitrary metrics use the two-point base, marking one eigenvalue on each component: its cone is a path. With a point as background and no low marking, the construction gives existence. A fixed first-index exact stratum carries the continuous ordered eigenvalue, so free null-homotopy on spheres implies the based zero class after transport along the base point path. This proves Theorem~\ref{thm}.
\end{proof}

\begin{corollary}\label{cor:multi}
One may prescribe finitely many distinct exact eigenvalues of chosen multiplicities \(m_a\) with \(\rho^2\lambda_a\) in prescribed nonempty open intervals \(J_a\subset(0,\infty)\), with simultaneous regularity, at every point of the filling. In the absence of base conditions this works on a finite piecewise Lipschitz background family possessing common flat insertion balls. On one metric this leaves finitely many original eigenvalues and total volume arbitrarily close to their original values.
\end{corollary}
\begin{proof}
Prepare \(d+1\) models for each multiplicity. By constant rescaling choose central targets successively in the respective intervals, escaping all old model spectra and ensuring that no old target belongs to the new model spectrum; the excluded ratios form a countable set. Discreteness allows fixed small pairwise disjoint parameter intervals with cross-model isolation. The compactness argument in Lemma~\ref{slope} applies with the appropriate number of pairings at each site. Since at most \(d\) sites are bad in total, each group has a good site. The weighted correction works with block sizes \(m_a(m_a+1)/2\). Finite original spectra converge by \eqref{mass} and the volume addition is \(O(\rho^n+(1+T)\varepsilon^n)\). First flatten any necessary balls with arbitrarily small uniform perturbation; for exact volume if desired rescale globally, leaving slack in the target windows.
\end{proof}
\begin{remark}
The approximation statement of Corollary~\ref{cor:multi} concerns the finite list of original eigenvalues and total volume. The homotopies of Theorem~\ref{thm} are continuous in the smooth topology of the space of metrics.
\end{remark}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}